\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.85in,centering]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Exponential Riesz bases on convex bodies},
  pdfauthor={Shiwei Chen}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\id}{\mathbf 1}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathcal D}
\newcommand{\HH}{\mathcal H}
\newcommand{\J}{\mathcal J}
\newcommand{\K}{\mathcal K}
\newcommand{\PP}{\mathsf P}
\newcommand{\TT}{\mathcal T}
\newcommand{\Y}{\mathcal Y}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\lin}{span}
\DeclareMathOperator{\relint}{relint}
\DeclareMathOperator{\Int}{int}
\DeclareMathOperator{\vN}{vN}

\title{Exponential Riesz bases on convex bodies}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 18, 2026}

\begin{document}
\begin{abstract}
A convex body admitting a Riesz basis of exponentials is a centrally
symmetric polytope with centrally symmetric facets. In dimensions two
and three this characterizes the zonotopes, for which existence was
proved by Debernardi and Lev. We obtain polyhedrality by interchanging
two one-sided limits in the stationary projection comparison of
Ortega-Cerd\`a. At a flat face the limiting projections can have
incomparable ranges. We prove a trace identity for their alternating
differences which gives cancellation of signed face volumes separately
on cosets of a joint eigenvalue group. In dimension four we construct a
convex polytope with an exponential Riesz basis and trapezoidal
two-faces that admits no translational multi-tiling of any finite level.
\end{abstract}
\maketitle

\section{Introduction}

Let $\Omega\subset\R^d$ be bounded and measurable, with positive
Lebesgue measure. Write $e(s)=\exp(2\pi i s)$. A countable set
$\Lambda\subset\R^d$ gives an \emph{exponential Riesz basis} on
$\Omega$ if the synthesis map
\[
 (a_\lambda)_{\lambda\in\Lambda}\longmapsto
 \sum_{\lambda\in\Lambda} a_\lambda e(\lambda\cdot x)
\]
extends from finite sequences to a bounded isomorphism of
$\ell^2(\Lambda)$ onto $L^2(\Omega)$. We allow arbitrary real
frequencies. A convex body is compact and convex with nonempty
interior. A zonotope is a Minkowski sum of finitely many segments.

\begin{theorem}\label{thm:main}
Let $K$ be a convex body in $\R^d$, $d\ge2$.
If $K$ admits an exponential Riesz basis, then $K$ is a centrally
symmetric polytope and every facet of $K$ is centrally symmetric.
For $d=2$ and $d=3$, $K$ admits such a basis if and only if it is a
zonotope.
\end{theorem}

In the plane the answer is precisely the centrally symmetric polygons.
In three dimensions the regular octahedron, dodecahedron and
icosahedron are excluded. Each is centrally symmetric and has opposite facets
of equal area. The obstruction occurs one dimension lower, at the
edges of a single facet.

The positive direction in both dimensions is due to Debernardi and
Lev \cite[Theorem~1.1]{DL}, whose 2019 preprint
\href{https://arxiv.org/abs/1907.04561v1}{arXiv:1907.04561v1}
established existence on zonotopes in all dimensions. Another sufficient condition is multiple tiling by a
lattice. Grepstad and Lev \cite{GrL} proved this for bounded Riemann
measurable sets, and Kolountzakis \cite{Kol} gave a linear algebra
proof for bounded measurable sets. A translational multi-tiling of level
$m$ by $K$ is a multiset $\mathcal L$ of translations such that
\[
                 \sum_{\ell\in\mathcal L}\id_K(x-\ell)=m
                 \quad\text{for a.e. }x.
\]
We always take $m$ to be a positive finite integer.

\begin{theorem}\label{thm:four}
In $\R^4$ put
\[
 C=\{x:|x_i|+|x_j|\le 1\ (i<j)\},\qquad
 C_\alpha=C+\sum_{i=1}^4[-\alpha_i/2,\alpha_i/2]e_i,
\]
where $e_i$ are the coordinate vectors. For all $\alpha_i\ge0$,
$C_\alpha$ admits an exponential Riesz basis. If the $\alpha_i$ are
positive, $C_\alpha$ has trapezoidal two-faces with unequal bases.
If each $\alpha_i$ is positive and irrational, $C_\alpha$ admits no
translational multi-tiling.
\end{theorem}

One can take all four lengths equal to $\sqrt2$. The starting body $C$
is the regular 24-cell. Its octahedral facets already show that the
basis property need not pass to facets, since $C$ has an orthogonal
exponential basis. The enlarged examples separate the basis property
from both sufficient conditions above. Whether central symmetry of a
polytope and its facets suffices in general in dimensions at least four
remains open here.

\subsection{Orthogonality and invertibility}
A set with an orthogonal basis of exponentials is called spectral.
Greenfeld and Lev \cite[Theorem 4.1]{GL} proved facet symmetry for
spectral convex polytopes and settled Fuglede's conjecture for
three-dimensional convex polytopes. Lev and Matolcsi \cite{LM} proved
the conjecture for convex bodies in every dimension. In particular,
a spectral convex body tiles by translations. For general polytopes
Lev and Liu \cite[Theorem 1.2]{LL} proved the vanishing of translational
Hadwiger invariants under spectrality. The corresponding dissection
conclusion also follows from weak tiling of the complement by a theorem
of Kolountzakis, Lev and Matolcsi \cite[Theorem 1.3]{KLM}.

For Riesz bases, Wan \cite[Theorem 1.1]{Wan} excluded balls and
convex polytopes having a facet without a parallel mate, among other
sets. For the excluded sets in his theorem, Wan also allows a product
with an arbitrary measurable factor of positive finite measure.
Ortega-Cerd\`a \cite{OC} excluded balls, bounded convex open sets
with $C^2$ boundary, triangles and convex polygons with an unpaired
edge. His stationary construction compares a discontinuous family of
spectral projections with a norm-continuous family of projections.
Two strictly nested limits of the former contradict the uniform
distance bound. We use this comparison in two ways.

First, a tangent direction that is a limit of secants but is itself
missed by the body produces nested limits. A closed-cone criterion then
gives polyhedrality, even if no boundary point has a neighborhood of
positive curvature. Second, across a pair of parallel facets, the
spectral projection can lose one subspace and gain another. A trace
measures these two subspaces after the common part is removed. The
difficulty at a ridge is that the individual changes can have infinite
trace. We show that their alternating difference is supported on a
projection of finite trace and that its trace is zero.

\subsection{Signed volumes along a flag}
A polyhedral set $P$ is a finite union of full-dimensional bounded
polytopes, up to null sets. Partition it into convex cells with
disjoint interiors. Fix an ordered orthonormal list $n_1,\ldots,n_k$
in $\R^d$, $1\le k\le d$, and set
\[
 N_i=\lin(n_1,\ldots,n_i),\qquad N=N_k .
\]
Starting at each cell $F_0$, take all chains
$F_0\supset F_1\supset\cdots\supset F_k$ in which $F_i$ is a facet of
$F_{i-1}$ with relative exterior unit normal $\delta_i n_i$,
$\delta_i\in\{-1,1\}$. The orthogonal projection $\pi_N F_k$ is a
point $c(F_k)$. We use Lebesgue measure in affine hulls and give a
point volume one.

\begin{theorem}\label{thm:flags}
Let $P\subset\R^d$ be a polyhedral set admitting an exponential
Riesz basis. Take $\Omega$ to be the union of the cell interiors.
For every choice of stationary comparison data satisfying
Lemma~\ref{lem:comparison} for $\Omega$, the associated action
satisfies the following identity simultaneously for every ordered
list as above and every $h\in N$,
\begin{equation}\label{eq:law}
 \sum_{\substack{\text{chains}\\c(F_k)\in h+\D_N}}
          \delta_1\cdots\delta_k\, |F_k|_{d-k}=0 .
\end{equation}
Here $\D_N\subset N$ is the group of joint eigenvalues of the
restriction of the action to $N$.
\end{theorem}

The joint condition requires one eigenfunction for all directions
in $N$. Appendix~\ref{sec:checks} illustrates the distinction from
separate eigenvalues. Summing over the finitely many cosets represented in
\eqref{eq:law} gives the ordinary signed flag sum. At $k=d$ the latter
vanishes by cancellation at the endpoints of each edge, whereas
\eqref{eq:law} keeps track of the locations of the endpoints.
Theorem~\ref{thm:main} uses only $k=1,2$. The complete flags in
Theorem~\ref{thm:four} will be applied directly to a proposed tiling.

We prove the comparison and polyhedrality in
Sections~\ref{sec:stationary} and~\ref{sec:cones}. Section~\ref{sec:trace}
treats a single jump. Sections~\ref{sec:compact}--\ref{sec:flagproof}
give the compactness and cancellation arguments for arbitrary flags.
The geometry and the construction occupy Sections~\ref{sec:geometry}
and~\ref{sec:four}. Appendix~\ref{sec:product} proves that the
necessity statements persist if the basis is given on a product with
an arbitrary bounded measurable factor of positive measure.

\section{Stationary projections}\label{sec:stationary}

Inner products are linear in the first argument. We use the spectral
theorem for strongly continuous unitary representations of Euclidean
space. The ambient dimension is denoted by $D$ to allow for products.

\begin{lemma}\label{lem:comparison}
Suppose that $\Omega\subset\R^D$ is bounded Borel, has positive
measure and admits an exponential Riesz basis. There are a compact
metric probability space $(X,\nu)$, a continuous ergodic measure-preserving
action $S_y$ of $\R^D$, and a bounded continuous function
$(x,y)\mapsto k_y(x)$ supported in a fixed compact set of $y$'s with
the following properties. On $H=L^2(X,\nu)$ write
\[
 U_y f=f\circ S_y,\qquad
 U_y=\int e(y\cdot\xi)\,dE(\xi),\qquad m_f g=fg .
\]
The operators
\begin{equation}\label{eq:pair}
 P_q=\int\id_\Omega(q+\xi)\,dE(\xi),\qquad
 M_q=\int e(q\cdot y)m_{k_y}U_y\,dy
\end{equation}
are orthogonal projections. The family $M_q$ is norm continuous and
there are $\gamma<1$ and a conull set $G\subset\R^D$ such that
\begin{equation}\label{eq:distance}
                         \norm{P_q-M_q}\le\gamma\quad(q\in G).
\end{equation}
The spectral measure of the unit constant $\id$ is $\delta_0$.
\end{lemma}

\begin{proof}
We give the kernel form of Ortega-Cerd\`a's comparison
\cite[Sections 2--5, in particular Propositions 5.1 and 5.2]{OC}.
Testing the lower synthesis bound on a difference of two exponentials
shows that $\Lambda$ has positive separation. Indeed their $L^2$
distance tends to zero as the frequency difference tends to zero.
Choose a smooth nonnegative bump $b$ of unit $L^2$ norm supported in
a ball about zero of radius less than half the separation. Shrinking
the ball if necessary, the transform
$\mathcal Fb(z)=\int b(v)e(v\cdot z)\,dv$ is bounded away from zero
on $\Omega$, since the phases there have real part at least $1/2$.

Write $Q$ for the projection onto the closed span of the orthonormal
translates $b(\cdot-\lambda)$, and $P=\mathcal F^{-1}m_{\id_\Omega}
\mathcal F$. The map $P: \ran Q\to\ran P$ is an isomorphism by the
basis hypothesis and the multiplier $\mathcal Fb$. Its adjoint is $Q$
on $\ran P$. With a common lower bound $c>0$ for the two maps,
\[
 \norm{(I-P)Q},\ \norm{(I-Q)P}\le\gamma=(1-c^2)^{1/2}.
\]
In $P-Q=P(I-Q)-(I-P)Q$ the two terms have orthogonal outputs and
act on complementary orthogonal inputs. Hence $\norm{P-Q}\le\gamma$.

The kernel
\[
             q_0(v,w)=\sum_{\lambda\in\Lambda}
                       b(v-\lambda)\overline{b(w-\lambda)}
\]
is bounded, uniformly Lipschitz, and zero for $|v-w|$ large. Take its
orbit closure $X$ for locally uniform convergence under
$S_y x(v,w)=x(v-y,w-y)$. This is compact and metrizable by
Arzel\`a--Ascoli. Each $x\in X$ defines a projection $Q_x$ satisfying
$\norm{P-Q_x}\le\gamma$. In fact $P$ commutes with translations, and
kernel convergence implies strong convergence on compactly supported
inputs by the uniform bound on propagation, then on all inputs by
contractivity. The projection identities pass to the strong limit.

A weak limit of orbit averages over expanding cubes is an invariant
probability, by the boundary-to-volume estimate. To choose an extreme
one, successively maximize the integrals of a countable dense family
of real continuous functions on the preceding compact face of invariant
probabilities. The intersection of these faces is a singleton.
Splitting this probability along an invariant set of intermediate
measure would contradict extremality. This gives $\nu$. Density of
continuous functions gives strong continuity of $U$, and $U_y\id=\id$.

Put $k_y(x)=x(0,-y)$. The continuous kernels satisfy
\[
 k_y(x)=\overline{k_{-y}(S_yx)},\qquad
 k_y(x)=\int k_z(x)k_{y-z}(S_zx)\,dz
\]
by self-adjointness and idempotence. Invariance and Fubini now give
$M_q^*=M_q=M_q^2$ in \eqref{eq:pair}, with the integral taken on
vectors. Compact support gives norm continuity by integration of the
phase difference.

To transfer the distance bound, let $C_R=[-R,R]^D$ and set
$w_R(y)=|C_R\cap(C_R+y)|/|C_R|$. For bounded $f\in H$ use
\[
 a_{x,f}(v)=|C_R|^{-1/2}\id_{C_R}(v)e(-q\cdot v) f(S_{-v}x).
\]
Then $\int_X\norm{a_{x,f}}_2^2\,d\nu(x)=\norm f^2$.
Average $\ip{(P-Q_x)a_{x,f}}{a_{x,g}}$ in $x$. Substitution of
$y=v-w$ and $x'=S_{-v}x$ gives the form on $f,g$ of the operator
\[
 \int w_R(y)e(q\cdot y)\big(p(y)I-m_{k_y}\big)U_y\,dy,\qquad
 p(y)=\int_\Omega e(-z\cdot y)\,dz .
\]
Its norm is at most $\gamma$ by Cauchy--Schwarz and density. The
second integral converges in norm to $M_q$ before subtraction. The
first has spectral multiplier $(\id_\Omega*F_R)(q+\xi)$, where
$F_R=|\mathcal F\id_{C_R}|^2/|C_R|$. Plancherel and dilation make
$F_R$ a probability approximate identity.

Fix a finite control measure $\sigma$ for $E$ by summing the spectral
measures of a dense sequence of unit vectors with weights $2^{-j}$,
$j\ge1$. Thus $\sigma(B)=0$ exactly when $E(B)=0$. Take $R\to\infty$
along a sequence for which the $L^1$ errors of the convolutions are
summable. Integration against $dq\,d\sigma(\xi)$ makes the shifted
errors summable as well. For almost every $q$ the multipliers therefore
converge $\sigma$-almost everywhere. They are bounded by one, so the
spectral theorem gives strong convergence and \eqref{eq:distance}.
\end{proof}

\begin{lemma}\label{lem:quotient}
Let $R,S,M$ be projections in a unital operator $C^*$-algebra, with
$\norm{R-M},\norm{S-M}\le\gamma<1$. Their first two ranges cannot be
strictly nested. If $RS=SR=C_0$, there is a partial isometry in the
algebra with initial and final projections $R-C_0$ and $S-C_0$.
\end{lemma}
\begin{proof}
On $\ran R$, compression by $M$ and its adjoint are bounded below by
$(1-\gamma^2)^{1/2}$ by Pythagoras. Thus $M$ maps $\ran R$ and
likewise $\ran S$ isomorphically onto $\ran M$. Strict nesting would
give surjectivity on the smaller space and injectivity on the larger
one, an impossibility \cite[Lemmas 2.2 and 2.3]{OC}.

When $R$ and $S$ commute the isomorphism between their ranges obtained
by way of $M$ is
\[
              F=SM(MSM+I-M)^{-1}MR .
\]
Indeed $MSM\ge(1-\gamma^2)M$. This map fixes $\ran C_0$ pointwise.
With that summand first it has upper triangular block form with
identity in the first diagonal block. Consequently $BFA$ is invertible
from $\ran A$ to $\ran B$, where $A=R-C_0$, $B=S-C_0$. Its polar part
$BFA(AF^*BFA+I-A)^{-1/2}$ belongs to the algebra. This takes the
quotient by the common space before comparing the two differences.
\end{proof}

\section{Two orders of approach to the boundary}\label{sec:cones}

For a convex body $K\subset\R^d$ write $O=\Int K$. Contracting about an
interior point shows $|\partial K|=0$. We may take $\Omega=O\times L$,
where $L\subset\R^b$ is a bounded Borel representative of a measurable
set of positive measure. When $b=0$ the second factor has one point of
mass one. Throughout this section assume $\Omega$ has a basis as in
Lemma~\ref{lem:comparison}.

\begin{lemma}\label{lem:radial}
At every $p\in K$ the radial cone $C_p=\R_+(K-p)$ is closed, where
$\R_+=[0,\infty)$.
\end{lemma}
\begin{proof}
Suppose $v\in\overline{C_p}\setminus C_p$. Every point $p+sv$ with
$s>0$ lies outside $K$. Yet if $w\in O-p$ and $a>0$ then
$v+aw\in\R_{>0}(O-p)$. Indeed choose $v'\in C_p$ so close that
$w+(v-v')/a\in O-p$, and combine this interior direction with $v'$
by convexity. Thus $p+s(v+aw)\in O$ for every sufficiently small
$s>0$ at fixed $a$.

Choose $u\in L$ with conull slice of $G$ in \eqref{eq:distance}.
For a.e. $w\in O-p$ we have $(p+sv+tw,u)\in G$ for a.e. $s,t>0$,
by Fubini and the nonsingular change of variable in $w$ at fixed $s,t$.
Fix such a $w$. The same assertion holds for a.e. $s,a>0$ with $t=sa$.
For $\xi=(y,z)$ compare
\begin{align*}
 b_1(\xi)&=\id_L(u+z)\lim_{s\downarrow0}\lim_{t\downarrow0}
                         \id_O(p+y+sv+tw),\\
 b_2(\xi)&=\id_L(u+z)\lim_{a\downarrow0}\lim_{s\downarrow0}
                         \id_O(p+y+s(v+aw)).
\end{align*}

Both limits exist and $b_1\le b_2$. To see this, the inverse image
of $O$ in the positive $(s,t)$ quadrant is open convex. Its intersections
with lines give the inner limits. The $s$ for which it contains a short
vertical interval reaching down to $t=0$ form an interval, possibly
empty. The slopes of short rays from the origin lying in the inverse
image also form an interval, by interpolation at equal $s$. This gives
the outer limits. If the first value is one, the origin belongs to the
closure and there is a vertical interval $s=s_0$, $0<t<t_0$ in the set.
The open segments joining the origin to that interval lie inside, so
the second value is one.

At $\xi=0$ we have $b_1(0)=0$ by closedness of $K$ and the missed ray,
and $b_2(0)=1$ by the inward perturbation. Take the outer parameters
tending to zero through conull sets and the inner ones through the
corresponding conull slices. Bounded convergence in the spectral
theorem twice, and norm continuity of $M$, put both limiting projections
within $\gamma$ of $M_{(p,u)}$. Their ranges are strictly nested since
$\id$ has spectral mass one at zero. This contradicts
Lemma~\ref{lem:quotient}.
\end{proof}

For example, at the origin of the epigraph of $x^2$, the interior test
is $t>s^2$ or, on the second path, $a>s$. The disk of radius one
centered at $(0,1)$ gives $s^2+(1-t)^2<1$ with the same two limits.

\begin{lemma}[Closed-cone criterion]\label{lem:klee}
A convex body all of whose radial cones are closed is a polytope.
\end{lemma}
\begin{proof}
We include the argument for this criterion of Klee
\cite[Proposition 5.8]{Klee}. Induct on the affine dimension, starting with points.
Fix $p$ and write $C=C_p$. For $y\in C\setminus\{0\}$ choose
$\delta>0$ with $p+2\delta y\in K$. At $z=p+\delta y$ we have
$C_z=C+\R y$. In fact $C_z$ contains both signs of $y$ and then all
of $K-p$, while $K-z\subset C+\R y$. In particular $C+\R y$ is closed.

Split off the lineality space $W=C\cap(-C)$ and write
$C=W+C'$, $C'=C\cap W^\perp$. If $C'\ne\{0\}$, its unit directions
have compact convex hull missing zero by pointedness. Strict separation
gives a linear functional $\ell$ bounded below by a positive constant
on these directions. The base $B=C'\cap\{\ell=1\}$ is compact and of
smaller dimension. Its radial cone at $y\in B$ is
\[
 \{c-\ell(c)y:c\in C'\}
      =(C+\R y)\cap W^\perp\cap\ker\ell .
\]
Thus $B$ is a polytope by induction. In all cases $C$ is finitely
generated, using also a basis of $W$ with both signs.

Scale the generators into $K-p$. By eliminating linear dependences,
each $x\in C$ is a nonnegative combination of an independent sublist.
Since there are finitely many sublists, the coefficient sum is at most
$C_1|x|$ for a fixed $C_1$. For $x$ small the sum is at most one.
Hence $K$ agrees locally with $p+C$. A sufficiently small neighborhood
contains no extreme point other than possibly $p$, since a short
nonzero vector in the cone can be doubled. Compactness gives finitely
many extreme points. They span $K$ by convex hull, as is seen by
induction on supporting faces and by writing an interior point on a
chord.
\end{proof}

\section{A trace and the two sides of a facet}\label{sec:trace}

Fix $\R^D=N\oplus V$ orthogonally, and use mass one when $V=\{0\}$.
We first construct a trace for this splitting, then specialize to a
single normal. Write $y_V=\pi_Vy$, and similarly for other subspaces.

\subsection{Joint eigenvalues}
For a subspace $A\subset N$ let $\Y_A$ be the invariant sigma field
of $U|_A$, with invariance understood modulo null sets, and let
$\E_A$ be conditional expectation onto it. Put
\[
 E^A_\lambda=E\{\xi: \pi_A\xi=\lambda\},\qquad
 \D_A=\{\lambda\in A:E^A_\lambda\ne0\}.
\]
Thus $E^A_0=\E_A$ and
\begin{equation}\label{eq:expect}
                        \E_A\E_B=\E_{A+B}
\end{equation}
by the joint spectral resolution. The identity extends from $L^2$
to $L^1$ by truncation.

\begin{lemma}\label{lem:eigen}
The set $\D_A$ is a countable additive subgroup of $A$. For each
$\lambda\in\D_A$ there is a modulus-one eigenfunction $\psi_\lambda$
such that
\begin{equation}\label{eq:eigen}
           E^A_\lambda=m_{\psi_\lambda}\E_A m_{\overline{\psi_\lambda}} .
\end{equation}
\end{lemma}
\begin{proof}
Distinct eigenspaces are orthogonal in a separable space. In one
nonzero eigenspace take a countable dense sequence. The union of its
nonzero sets contains the support of every member modulo null sets.
The whole group preserves this eigenspace, so the union has measure
one by ergodicity of the full action. The individual nonzero sets
are $A$-invariant. At each point use the first nonzero function divided
by its modulus. The resulting eigenfunction identifies the invariant
space unitarily with the eigenspace by multiplication. Products and
conjugation give the group assertion.
\end{proof}

\subsection{Integration in the tangential variables}
On $\HH=L^2(V,dt;H)$ put
\[
 D_y(t)=e(t\cdot y)U_y,\qquad
 \A=\vN\{m_f,D_y:f\in L^\infty(X),\ y\in\R^D\},
 \qquad E_0=E^N_0 .
\]
Here $\vN$ denotes the generated von Neumann algebra. The span of
$m_fD_y$ is a unital star algebra. Its weak operator closure consists
of fields $Z_t$, since the generators commute with scalar multipliers
in $t$. Indeed, localize a countable dense rational vector space of
constant sections to bounded boxes. Commutation gives consistent
images and localization to arbitrary measurable subsets gives the
operator bound pointwise almost everywhere. Extend by density.

The spectral resolution of $D_y$ is that of $t+\xi$ in each fiber,
by uniqueness of Fourier transforms. In particular $E_0\in\A$ by
restriction to $N$. All bounded Borel cuts in $t+\xi$ belong to $\A$,
as does $M_{t+h}$ for fixed $h$, by weak integration in \eqref{eq:pair}.
For a bounded Borel set $B\subset V$ use the notation
\[
                    Q_B(t)=\int\id_B(t+\xi_V)\,dE(\xi).
\]

\begin{lemma}\label{lem:planch}
On the corner $E_0\A E_0$ the formula
\[
             \tau_0(Z)=\int_V\ip{Z_t\id}{\id}\,dt,\qquad Z\ge0 ,
\]
defines a faithful normal trace. In particular for every $Z$ in this
corner,
\begin{equation}\label{eq:planch}
        \int_V\norm{Z_t\id}^2\,dt=\int_V\norm{Z_t^*\id}^2\,dt
\end{equation}
with infinity allowed on both sides.
\end{lemma}
\begin{proof}
Use the minus sign in the tangential Fourier transform. On
$L^2(V;E_0H)$ define $J$ by
\[
 \widehat{Jh}(\eta)=U_\eta\overline{\widehat h(-\eta)},\qquad
 \widehat h(\eta)=\int_V e(-t\cdot\eta)h(t)\,dt .
\]
It is an antiunitary involution by Plancherel since $U$ commutes with
conjugation. Test with $h(t)=\phi(t)u$ where $\phi$ is Schwartz and
$u\in E_0H$ is smooth for the $V$-action. Such $u$ are dense by
convolution along the action. All orbit derivatives are bounded, so
both $h$ and $Jh$ are Schwartz. We claim
\begin{equation}\label{eq:J}
 \int_V\ip{Z_t^*\id}{h(t)}\,dt
       =\overline{\int_V\ip{Z_t\id}{Jh(t)}\,dt}.
\end{equation}
For $Z=E_0m_fD_y E_0$, putting $g=\E_N f$, we have
\[
 Z_t\id=e(t\cdot y)g,\qquad
 Z_t^*\id=e(-t\cdot y)U_{-y_V}\bar g .
\]
Substitution at the Fourier arguments $y_V$ and $-y_V$ proves
\eqref{eq:J}. Each pairing is weak operator continuous up to
conjugation. For example split the test between the input
$\norm{h(t)}^{1/2}\id$ and the output test $h(t)/\norm{h(t)}^{1/2}$,
zero on its zero set. These are square integrable since $h$ is
integrable. The same applies to $Jh$. Weak operator closure proves \eqref{eq:J}.

If $Z_t\id$ is square integrable, \eqref{eq:J} identifies $Z_t^*\id$
with $J(Z_\cdot\id)(t)$ a.e., by testing against a countable dense set
of smooth vectors and scalar test functions. The converse follows by
adjoints. This proves \eqref{eq:planch}. Normality follows by exhaustion
by boxes, on which the integrals are vector functionals. If $Z\ge0$
has zero trace then for any bounded $\Y_N$-measurable $g$,
$W=Z^{1/2}m_g E_0$ satisfies
$\tau_0(W^*W)=\tau_0(WW^*)\le\norm g_\infty^2\tau_0(Z)=0$.
Thus $Z_t^{1/2}g=0$ a.e. Taking a countable dense list in $E_0H$
proves faithfulness.
\end{proof}

\subsection{Extension of the trace}
We describe the conditional Hilbert spaces used below. Disintegrate
$\nu$ over $\Y_N$ and write $H_y$ for the conditional $L^2$ spaces,
with base measure $\nu_N$. This uses ordinary disintegration on a
standard probability space. The sigma field is countably generated
modulo null sets by separability of its $L^2$ space. Equivalently, the
conditional inner products are given by $\E_N(f\bar g)$. Applying
Gram--Schmidt to a countable uniformly dense family in $C(X)$ gives
measurable orthonormal bases in the fibers, padded with zeros. We
call their sections $f_i$.

For any section $f$ with $\E_N|f|^2\le1$, the contraction $V_f=m_fE_0$
belongs to $\A$ by strong approximation with truncations. With
$V_i=V_{f_i}$ we have $\sum_iV_iV_i^*=I$ strongly. The same construction
in the range of a decomposable projection over $\Y_N$ shows that every
such projection, independent of $t$, belongs to $\A$. For $Z\ge0$ set
\begin{equation}\label{eq:trace}
                  \tau(Z)=\sum_i\tau_0(V_i^* Z V_i).
\end{equation}
This is normal and faithful. To see it is tracial, insert
$\sum_j V_jV_j^*=I$ in $\tau(Z^*Z)$, apply \eqref{eq:planch} to the
corner blocks $V_j^*ZV_i$ and interchange the nonnegative sums. For
positive $Z$ in the corner, the same calculation on $Z^{1/2}V_i$
shows $\tau(Z)=\tau_0(Z)$.

\begin{lemma}\label{lem:trace}
Let $R$ be an orthogonal projection on $H$, decomposable over $\Y_N$
with fiber ranks at most $l$. As a constant field in $t$ it satisfies
\[
                        \tau(RQ_B R)\le l|B|.
\]
For every $\lambda\in N$,
\begin{equation}\label{eq:eigentrace}
                 \tau(E^N_\lambda Q_B)=\id_{\D_N}(\lambda)|B|.
\end{equation}
The trace $\tau$ is semifinite.
\end{lemma}
\begin{proof}
Take $l$ orthonormal range sections $g_j$ padded by zeros. As
$R=\sum_j V_{g_j}V_{g_j}^*$, cyclicity on positive products and
spectral Fubini give
\[
 \tau(RQ_B R)=\sum_j\int_V\norm{Q_B(t)g_j}^2\,dt
       =|B|\sum_j\norm{g_j}^2\le l|B|.
\]
An existing eigenspace has one section of modulus one by
Lemma~\ref{lem:eigen} and its projection commutes with $Q_B$.
This gives \eqref{eq:eigentrace}. Taking partial frames and expanding
boxes gives finite-trace contractions $RQ_B R$ tending strongly to
$I$. Compressing these by $Z^{1/2}$ for $Z\ge0$ proves semifiniteness.
\end{proof}

For $V=\{0\}$, full ergodicity gives $E_0H=\C\id$ and the formula
is the ordinary operator trace.

\subsection{The first jump}
The following special case illustrates why passing to a quotient is
useful. Assume $P\times L$ admits a basis, where $P$ is polyhedral
and $L$ is as in Section~\ref{sec:cones}. Lift a unit vector
$n\in\R^d$ by zeros and put $N=\R n$. In the first factor, let $F_c^\pm$
be the exterior boundary pieces with outer normal $\pm n$ in the plane
$x\cdot n=c$, translated into $n^\perp$. Subdivide interfaces first
and count the exterior boundary once.

\begin{proposition}\label{prop:facet}
For every $a\in\R$,
\begin{equation}\label{eq:facet}
     \sum_{(c-a)n\in\D_N}|F_c^+|
                =\sum_{(c-a)n\in\D_N}|F_c^-| .
\end{equation}
In the convex case each facet has a parallel mate of equal area, and
the width in that direction times $n$ belongs to $\D_N$.
\end{proposition}
\begin{proof}
Use the union of the cell interiors as representative of $P$ and
a bounded Borel representative of $L$. Changing the product on a
Lebesgue null set leaves $P_q$ unchanged for almost every $q$,
by Fubini with the control measure $\sigma$ of
Lemma~\ref{lem:comparison}.
Take strong limits $R,S$ of $P_{t+(a-s)n},P_{t+(a+s)n}$ as
$s\downarrow0$ on $\HH$. The polyhedral indicators have one-sided
limits on each normal line, and the factor $L$ is fixed. Fubini gives
a sequence of $s$ for which \eqref{eq:distance} holds on both slices
for almost every $t$. Thus $R,S$ commute and are within $\gamma$ of
$M_{t+an}$.

For each $\xi$ the $t$ giving a hit on a lower-dimensional face or an
oblique facet form a null set in $V$. Integrate this assertion against
$\sigma$. The projections $A=R-RS$ and $B=S-RS$ therefore have
orthogonal decompositions into
\[
              A_c=E^N_{(c-a)n} Q_{F_c^+\times L},\qquad
              B_c=E^N_{(c-a)n} Q_{F_c^-\times L},
\]
respectively. In particular only the indicated eigenvalues contribute.
By Lemma~\ref{lem:quotient} there is $W\in\A$ with $W^*W=A$, $WW^*=B$.
Thus the sums of the traces agree, and \eqref{eq:eigentrace} gives
\eqref{eq:facet} after cancellation of $|L|$.

Explicitly, for surviving heights let $\psi^c$ correspond to $(c-a)n$.
Consider the blocks
\[
             m_{\overline{\psi^d}} B_d W A_c m_{\psi^c}\in E_0\A E_0 .
\]
Summing the left side of \eqref{eq:planch} over $d$
at fixed $c$ gives $\int_V\norm{A_c(t)\psi^c}^2\,dt=|F_c^+||L|$.
On the adjoint side the sum over $c$ at fixed $d$ gives $|F_d^-||L|$.
This calculation involves only finite integrals even if $RS$ has
infinite trace. For a convex polytope there is at most one facet of
each oriented normal. Taking $a$ at its height proves the last claim.
\end{proof}

\subsection{Curved patches}
The same two projections also detect curvature when translated
boundaries overlap. We record the local version to distinguish this
test from the closed-cone argument. Compare the zero-overlap condition
in \cite[Remark 6.4]{OC}.

\begin{proposition}\label{prop:jet}
Let $U\subset\R^d$ be bounded open with finite boundary area. Assume
that, apart from a surface-null set, its boundary consists of $C^2$
hypersurface patches with $U$ locally on just one side. Write $n$ for
the exterior unit normal and $S=Dn|_{n^\perp}$. Suppose
$\int_{\partial U}|\det S|<\infty$ on the regular part. Let $\Sigma$
be the regular points with $\det S\ne0$.

If $U\times L$ admits an exponential Riesz basis, take
$N=\R^d\times\{0\}$ and identify $\D_N$ with a subgroup of $\R^d$.
For surface-a.e. $p\in\Sigma$ the following two sets are finite and
have the same cardinality, with the two signs taken separately.
They are
\[
 \{q\in\Sigma:q-p\in\D_N,\quad
             (n(q),S(q))=\pm(n(p),S(p))\}.
\]
We identify parallel tangent spaces by translation.
\end{proposition}
\begin{proof}
On $\Sigma$ the normal map is locally invertible. Divide it into
countably many measurable parts on which it is injective. Change of
variables and the curvature integral give finite fibers over $u$ and
$-u$ for almost every $u$ on the unit sphere. The exceptional
directions have surface-null preimage in $\Sigma$.

For any fixed $z\in\R^d$, at almost every $p\in\Sigma$ with
$p+z\in\partial U$ the two translated graphs have equal derivatives
through order two. Indeed the irregular part is null and transverse
intersections have lower dimension. In common graph coordinates the
difference vanishes on the coincidence set. Its differential vanishes
at density points there, since a nonzero differential would exclude
a cone of positive density. Apply the same argument to the components
of the gradient on their zero sets. Countably many charts suffice.
Consequently the two normals and their derivatives agree up to a
simultaneous sign.

Use Fubini in $p$ and the projection of $\sigma$ to $N$. For almost
every $p$ the only boundary hits of positive spectral relevance lie
in the finite normal fibers just described, hence at atoms $q-p$ in
$\D_N$. Approach $p$ in two small open cones about $-n(p)$ and $n(p)$,
taking good slices in \eqref{eq:distance} for almost every extra
variable. At each surviving boundary point the approaches are
transverse. Elsewhere the two limits coincide. After removing their
common part the projections are sums of $E^N_{q-p}Q_L$ for the
respective signs. Lemmas~\ref{lem:quotient} and~\ref{lem:trace}
equate their traces, with each summand of trace $|L|$.
\end{proof}

For a convex body $S$ is positive semidefinite wherever defined, so
a nondegenerate patch cannot have a partner with the opposite sign.
For comparison, the region $|x|^2<z<|x|^2+1$ over $(0,1)^{d-1}$
has two translated graphs with opposite orientations. Reducing $x$
and then $z$ modulo the integers identifies it almost everywhere with
a fundamental domain of $\Z^d$.

\section{Compactness for transverse spectral projections}\label{sec:compact}

Write $\K_\tau$ for the norm-closed ideal of $\A$ generated by
finite-trace projections. If $\tau(Z^*Z)<\infty$, then $Z\in\K_\tau$
by cutting $|Z|$ above positive thresholds. A finite list of elements
of $\K_\tau$ can be approximated in norm by compressing with one
finite-trace projection on both sides. Indeed the left and right
supports of $aeb$ have trace at most $\tau(e)$ by polar decomposition.
Finite joins have trace at most the sum, by applying this fact to
$(I-e)f$ for two projections $e,f$. Approximate by finite sums of
such products. Every projection in $\K_\tau$ has finite trace, since
compression within distance less than one makes the map to the
compressing space bounded below on its range. These statements also
hold in matrices with the unnormalized matrix trace.

Consider a finite product $T_t$ of the following operators. All their parameters except $t\in V$ are fixed.
\begin{itemize}
\item $m_f$ for $f\in L^\infty(X)$, $D_y(t)$, and $M_{t+h}$,
\item half-space or equality cuts in $t+\xi$ and finite Boolean
combinations of these cuts.
\end{itemize}
We allow their adjoints. In the product mark certain factors of the
form $E^{B_i}_{\lambda_i}$, $B_i\subset N$. These are intersections
of equality cuts. The order of the intervening operators matters.

\begin{proposition}\label{prop:compact}
If the marked subspaces span $N$, then $Q_B T\in\K_\tau$ for every
bounded Borel $B\subset V$.
\end{proposition}

The point is to approximate the ranges of all $T_t$ by one space of
bounded conditional dimension. To do so we must permit different
values of $t$ on different columns.

\subsection{Conditional column norms}
For a list $F=(f_1,\ldots,f_m)$ in $H$ disintegrate over $\Y_A$,
$A\subset N$, as in Section~\ref{sec:trace}. Regard $F(y)$ as an
operator from $\C^m$ into the conditional fiber. For $p=4/3,2,4$ put
\begin{equation}\label{eq:column}
 \norm F_{A,p}^2=\int\norm{F(y)}_{S^p}^2\,d\nu_A(y),\qquad
 \norm{F(y)}_{S^p}^p=\Tr\big((F(y)^*F(y))^{p/2}\big).
\end{equation}
The Gram matrix has entries $\E_A(\bar f_i f_j)$. For fixed $m$
these norms are equivalent to the Hilbert column norm. At $A=0$
the fibers are one-dimensional and all three squared norms equal
$\sum_j\norm{f_j}^2$. Below we fix $p=4/3$.

\begin{lemma}\label{lem:condition}
Acting on every column by the same layer gives
\[
             \norm{E^B_\lambda F}_{A+B,p}\le\norm F_{A,p}.
\]
\end{lemma}
\begin{proof}
Modulus-one multipliers preserve each norm, so by \eqref{eq:eigen}
it suffices to take $G=\E_B F$. For a $B$-invariant list $Z$,
\eqref{eq:expect} applied to its Gram entries gives
$\norm Z_{A,4}=\norm Z_{A+B,4}$. Pairing $G$ against $Z$ amounts to
pairing $F$ against $Z$, of modulus at most $\norm F_{A,p}\norm Z_{A,4}$
by Schatten duality on each fiber and Cauchy--Schwarz on the base.

Such tests norm $G$. On the fibers for $A+B$ use
\[
           Z(y)=\norm{G(y)}_{S^p}^{2/3}\,
                    G(y)(G(y)^*G(y))^{-1/3},
\]
with inverse powers zero on the kernel. The coefficients are
$\Y_{A+B}$-measurable, so the columns are $B$-invariant. If $s_i$ are
the singular values of $G(y)$, then
\[
 \Tr(Z(y)^*Z(y))=\Big(\sum_i s_i^{4/3}\Big)\Big(\sum_i s_i^{2/3}\Big)
           \le m^{1/2}\norm{G(y)}_{S^p}^2 .
\]
Thus the columns are in $L^2$. Their pairing with $G$ equals
$\norm G_{A+B,p}^2$ and $\norm Z_{A+B,4}=\norm G_{A+B,p}$.
\end{proof}

\subsection{Varying thresholds}
\begin{lemma}\label{lem:cuts}
For $v\in\R^D$ and arbitrary real $b_j$, the operation
\[
       f_j\longmapsto E\{\xi:v\cdot\xi>b_j\}f_j
\]
is bounded in \eqref{eq:column} for $p=4/3$ by an absolute constant.
The same holds for a weak inequality and for equality.
\end{lemma}
\begin{proof}
We give the dimension-free Hilbert transform estimate and its
transference. Let $H_*$ have multiplier $-i\sgn$ in the minus Fourier
convention. For a Schwartz function $F$ with rectangular matrix values
the Cotlar identity is
\begin{equation}\label{eq:cotlar}
 (H_*F)^*H_*F=F^*F+H_*\big((H_*F)^*F+F^*H_*F\big).
\end{equation}
In fact $H_*$ commutes with adjoints and at nonzero input frequencies
$a,b$ one has
\[
 -\sgn(a)\sgn(b)=1-\sgn(a+b)(\sgn(a)+\sgn(b)).
\]
See also Lust-Piquard and Pisier \cite[p.~251]{LP}. Taking the
$L^2(\R;S^2)$ norm and using Plancherel and H\"older gives
\[
 \norm{H_*F}_{L^4(S^4)}^2\le\norm F_{L^4(S^4)}^2+
          2\norm{H_*F}_{L^4(S^4)}\norm F_{L^4(S^4)} .
\]
All constants are independent of the matrix dimensions.

Here are details of the change of time exponent. Take the maximal
dyadic intervals $I$ on which the mean of $\norm F_{S^4}$ exceeds
$\alpha>0$. Their total length is at most $\norm F_1/\alpha$, with
the $S^4$ norm understood. Replacing $F$ there by its means gives a
good part bounded by $2\alpha$ with $L^1$ norm at most $\norm F_1$.
The fourth-power bound controls its transform at height $\alpha$
by $C\norm F_1/\alpha$ in measure. Each remainder $b_I$ has mean zero.
Subtracting the Hilbert kernel at the center $c_I$ bounds the
difference off $3I$ by $C|I|/|x-c_I|^2$. Hence
$\int_{(3I)^c}\norm{H_*b_I}_{S^4}\le C\norm{b_I}_1$. Summing and
including the triples gives weak type $(1,1)$. Split the input at
size $\alpha$, use this weak bound above it and the fourth-power
bound below it. Integrate the distribution at $2\alpha$ against
$\alpha\,d\alpha$. For $s=\norm{F(x)}_{S^4}$ the two inner integrals
are $\int_0^s s\,d\alpha=s^2$ and
$\int_s^\infty s^4\alpha^{-3}\,d\alpha=s^2/2$. This proves the strong
$L^2(\R;S^4)$ bound. Duality gives the $L^2(\R;S^{4/3})$ bound, with
arbitrary separable target fiber by finite approximation. Integrating
over the base proves the time $L^2$ estimate with values in
\eqref{eq:column}.

The group $T_sF=(e(-sb_j)U_{sv}f_j)_j$ acts isometrically for
\eqref{eq:column}, since the Gram matrix translates and is conjugated
by a diagonal unitary. It is strongly continuous by equivalence of
norms for fixed $m$. If an $L^1$ kernel $k$ is supported in $[-R,R]$,
apply convolution to
$\id_{[-L-R,L+R]}(a)T_a F$ and integrate on $[-L,L]$. On this interval
the output is $T_a\int k(s)T_{-s}F\,ds$. Letting $L\to\infty$ bounds
the transferred operator by the time convolution norm. Truncation in
$L^1$ removes the support restriction.

For $0<u<w$ take the differences of conjugate Poisson kernels
\[
 k(s)=\frac{s}{\pi(s^2+u^2)}-\frac{s}{\pi(s^2+w^2)},\qquad
 \widehat k(\rho)=-i\sgn(\rho)
       (e^{-2\pi u|\rho|}-e^{-2\pi w|\rho|}).
\]
They are integrable and their convolution norms are bounded by twice
the Hilbert transform bound, by the Poisson probability kernels.
As $u\downarrow0$, $w\uparrow\infty$ the spectral theorem gives the
sign multiplier in $v\cdot\xi-b_j$, up to $-i$, with zero at equality.
Convergence in the Hilbert norm gives convergence in \eqref{eq:column}
for fixed $m$. Averages of $T_s$ on expanding intervals give the
equality projection with bound one. Combining these multipliers with
the identity proves the lemma.
\end{proof}

\subsection{One approximating projection for all parameters}
\begin{proof}[Proof of Proposition~\ref{prop:compact}]
Choose $t_j\in V$ independently for the columns. Each unmarked
factor acts boundedly on \eqref{eq:column}, uniformly in $m,A,t_j$.
For $m_f$ this is the ideal inequality on each fiber and for $D_y$
it is isometry. For a half-space cut the thresholds are shifted by
$-v\cdot t_j$, so Lemma~\ref{lem:cuts} applies. For $M_{t_j+h}$
integrate the bounds in \eqref{eq:pair} on vectors. In particular no
norm approximation of $U_y$ by nearby translates is needed.
Starting at $A=0$, read the product from right to left, changing
$A$ to $A+B_i$ at each marked factor by Lemma~\ref{lem:condition}.
The final subspace is $N$, so
\begin{equation}\label{eq:columns}
          \norm{(T_{t_j}u_j)_j}_{N,p}^2\le C_T^2\sum_j\norm{u_j}^2 .
\end{equation}

For a positive integer $r$, consider the positive contractions $Q$
on $H$ decomposable over $\Y_N$ with conditional trace at most $r$
almost everywhere. They form a weak operator compact convex set.
Decomposability is commutation with the base multipliers. The trace
constraint is closed by testing finite partial diagonal sums in a
measurable orthonormal basis, integrated over arbitrary base sets.
Use weak operator compactness of the unit ball.

For finitely many unit inputs $u_j$ with parameters $t_j$ and
probability weights $a_j$, apply \eqref{eq:columns} to
$F=(\sqrt{a_j}\,T_{t_j}u_j)_j$. On each fiber let $Q$ project onto
the first $r$ left singular directions, or the range if smaller.
The choice is measurable by diagonalizing the finite Gram matrix
and resolving ties by Gram--Schmidt in coordinate order. For decreasing
singular values $s_i$, the bound
$s_{r+1}\le r^{-1/p}\norm{F(y)}_{S^p}$ gives
\[
        \sum_{i>r}s_i^2\le r^{1-2/p}\norm{F(y)}_{S^p}^2
                       =r^{-1/2}\norm{F(y)}_{S^p}^2 .
\]
Consequently
\[
       \sum_j a_j\ip{(I-Q)T_{t_j}u_j}{T_{t_j}u_j}
                  \le C_T^2 r^{-1/2}.
\]

For a fixed list of tests the vector of individual errors ranges over
a compact convex set. If it missed the closed lower box with all upper
endpoints $C_T^2r^{-1/2}$, strict separation would give a nonnegative
normal, which we could normalize to probability weights. This contradicts
the last estimate. The finite intersection property gives one $Q$ for
all tests at once. For $R=\id_{[1/2,1]}(Q)$ the fiber ranks are at
most $2r$ and $I-R\le2(I-Q)$. Hence
\[
                     \sup_{t\in V}\norm{(I-R)T_t}
                            \le \sqrt2 C_T r^{-1/4}.
\]
Here the fields are the concrete representatives given by the product.
Lemma~\ref{lem:trace} gives $\tau(RQ_B R)\le2r|B|$, so $Q_B R T$
belongs to $\K_\tau$. Let $r$ tend to infinity.
\end{proof}

\section{An alternating identity for projections}\label{sec:identity}

The following algebraic step permits a trace calculation even when
every edge difference of the cube has support of infinite trace.
We extend $\tau$ linearly on each finite-trace corner.

\begin{proposition}\label{prop:cube}
Let $\mathcal C$ be a unital $C^*$-subalgebra of $\A$ and
$I_1,\ldots,I_k$ closed two-sided ideals of $\mathcal C$ such that
$I_*=\bigcap_i I_i\subset\K_\tau$. Let
$R_\eps\in\mathcal C$, $\eps\in\{0,1\}^k$, be pairwise commuting
projections. Suppose
\[
 R_\eps-R_{\eps'}\in I_i\quad\text{on every edge in direction }i,
 \qquad \norm{R_\eps-M}\le\gamma<1
\]
for a single projection $M\in\mathcal C$. Then the alternating sum is
supported by a finite-trace projection, and
\begin{equation}\label{eq:cube}
       \tau\left(\sum_\eps(-1)^{|\eps|} R_\eps\right)=0,\qquad
                  |\eps|=\sum_i\eps_i .
\end{equation}
\end{proposition}

\begin{proof}
We give the details of the projection class argument. For a
$C^*$-algebra $B$ use the external unitization $B^+$, even when $B$
has a unit. Take equivalence classes of matrix projections over $B^+$
up to zero blocks and partial isometries, with addition by block sum,
and form their Grothendieck group. We use only classes of projections
over $B$ and differences of such classes. Orthogonal projections add
in this group by the row formed from them. Equality means that the
two projections become equivalent upon adjoining a common projection
and zero blocks. Appending the complement of the common projection
replaces it by a scalar identity block. Equivalence becomes unitary
conjugacy after adjoining zeros, by the unitary
\[
             \begin{pmatrix}v&1-vv^*\\1-v^*v&-v^*\end{pmatrix}
\]
for a partial isometry $v$.

\emph{Passage to a split kernel.}
Suppose $\pi:B\to D$ has a star-homomorphic section $\sigma$ and
kernel $\J$. If projections $p,q$ over $\J$ have equal classes over
$B^+$ then they have equal classes over $\J^+$. Indeed, extend the maps
to the external units and to matrices. Take a unitary $U$ conjugating
$p+e$ to $q+e$ after stabilization, with $e$ the common scalar identity
block orthogonal to both. Since $\pi(U)$ commutes with $e$, the lift
$W=\sigma(\pi(U))$ commutes with $e$. Now $UW^*$ is identity modulo
$\J$ and conjugates $WpW^*+e$ to $q+e$ in matrices over $\J^+$.
The element $Wp$ over $\J$ witnesses equivalence of $p$ and $WpW^*$.
Cancel $[e]$ in the group.

\emph{The cube.}
Consider the tuple algebra
\[
 \TT=\{(a_\eps)\in\mathcal C^{2^k}:
       a_\eps-a_{\eps'}\in I_i\text{ on every edge in direction }i\}.
\]
Let $r_i$ reset the $i$th coordinate to zero. These commuting
endomorphisms are split evaluations, with constant extension along
coordinate $i$ as section. The tuple $R=(R_\eps)$ is equivalent in
$\TT$ to the constant tuple $M$ by polar decomposition of $MR$.
The inverse square root on the initial space belongs to $\TT$ by
the gap $RMR\ge(1-\gamma^2)R$, and likewise $MRM\ge(1-\gamma^2)M$.
Thus for the induced maps on classes,
\begin{equation}\label{eq:reset}
                      \prod_i(1-r_{i*})[R]=0 .
\end{equation}

For each Boolean function $\phi$ on the vertices let $D_\phi$ be the
product of $R_\eps$ where $\phi(\eps)=1$ and $I-R_\eps$ elsewhere.
These are orthogonal projections summing to $I$. If $\phi$ depends
on coordinate $i$, some edge difference acts on $D_\phi$ by $1$ or
$-1$, so $D_\phi\in I_i$. In particular
$(\phi(\eps)D_\phi)_\eps\in\TT$. Their orthogonal sum is $R$.
A pattern independent of any coordinate disappears in \eqref{eq:reset}.
All remaining $D_\phi$ lie in $I_*$. For these the tuple splits into
projections $e_\delta(D_\phi)$ supported at single vertices $\delta$
with $\phi(\delta)=1$.

If $\delta_i=1$, resetting coordinate $i$ kills $e_\delta(D_\phi)$.
If $\delta_i=0$, resetting adds a copy at the neighbor with that bit
set to one. Consequently
\[
 \prod_i(1-r_{i*})[e_\delta(D_\phi)]
              =(-1)^{k-|\delta|}[e_{(1,\ldots,1)}(D_\phi)] .
\]
Move negative coefficients to the other side as block sums. We have
equality of classes of two projections supported at the all-ones
vertex. Impose successively vanishing on the faces $\eps_i=0$.
At each step the reset is still split on the preceding kernel because
the resets commute. The split-kernel argument descends the equality
to the last ideal, which is $I_*$ at that vertex.

\emph{Taking the trace.}
Map this equality into the unitization of $\K_\tau$. Write $p,q$
for the resulting finite-trace projections and $U$ for a stabilizing
unitary as above. In matrices over $\A$ its image is a unitary
$\widetilde U=S+X$ with $S$ scalar and entries of $X$ in $\K_\tau$.
Choose a finite-trace projection $f$ containing the left and right
supports of all entries of $p,q$, and so large that for $F=fI_m$
we have $\norm{X-FXF}<\eta$. Such supports are finite by polar
decomposition of the rows of a finite-trace projection and their
adjoints. Here the projections are already block sums of $D_\phi$.
The approximation follows from Section~\ref{sec:compact}. We have
\[
 \norm{F\widetilde U-\widetilde U F}=\norm{FX-XF}
             \le 2\norm{X-FXF}<2\eta .
\]
Thus both products of $F\widetilde U F$ with its adjoint differ from
$F$ by at most $4\eta^2$. For small $\eta$ its polar unitary in the
corner differs from it by a quantity tending to zero with $\eta$.
Since $F$ commutes with $p,q,e$, this unitary conjugates $p+eF$
within distance less than one of $q+eF$. The two projections are
equivalent in the finite corner, and the finite trace of $eF$ cancels.
This proves equality of the matrix traces of $p$ and $q$.

Finally all patterns missing a coordinate cancel in the actual
alternating sum. Its support is dominated by the finite sum of the
remaining $D_\phi$ and its coefficients are those in
\eqref{eq:reset} up to the common factor $(-1)^k$. This proves
\eqref{eq:cube}.
\end{proof}

\section{Proof of the flag identity}\label{sec:flagproof}

\begin{proof}[Proof of Theorem~\ref{thm:flags}]
Fix any comparison data as in Lemma~\ref{lem:comparison} for the
union of the cell interiors, with $D=d$. Such data exist by that
lemma. Fix the ordered normals and $h\in N$, and put $V=N^\perp$
as before.

\subsection*{The limiting projections}
Write the bounding inequalities of each cell as $a\cdot x\le b$.
At $t+h$, $t\in V$, approach through offsets $u\in N$ with the
$n_k$ component dominant, then $n_{k-1}$, down to $n_1$ smallest.
For $\eps\in\{0,1\}^k$ the prescribed sign of the $i$th component is
$2\eps_i-1$. More precisely, for every bounding normal $a\in N$
require
\begin{equation}\label{eq:cones}
 \sgn(a\cdot u)=(2\eps_i-1)\sgn(a\cdot n_i),
       \qquad i=\max\{j:a\cdot n_j\ne0\}.
\end{equation}
These conditions define a nonempty open cone with the prescribed
component signs. Indeed components of magnitudes $\rho^{k-i}$ work
for sufficiently small $\rho>0$. We may include the corresponding
finite lists of restrictions in all successive face hulls as well.

By Fubini choose offsets in each cone tending to zero with
$t+h+u\in G$ for almost every $t$. For each $\xi$, equality
$a\cdot(t+h+\xi)=b$ with $a\notin N$ holds on a null set of $t$.
More generally, a face $G_0$ whose direction space fails to contain
$V$ is met on a null set. This remains true for $dt\,d\sigma(\xi)$
by Fubini. At a surviving point in the relative interior of $G_0$
every active facet $H'$ therefore satisfies
\[
        V\subset\lin(G_0-G_0)\subset a_{H'}^\perp,
                 \qquad a_{H'}\in N .
\]
Thus no oblique active face changes the limiting sign rule.

At equality for $a\in N$ accept the inequality exactly when
\eqref{eq:cones} gives a negative sign. For $a\notin N$ require
strict inequality everywhere. The resulting cell indicators are
pointwise disjoint even on the discarded null set, since acceptance
places a sufficiently small perturbation inside the cell. The sums
are Boolean combinations of the allowed spectral cuts in $t+\xi$.
By bounded convergence they give commuting strong limits $R_\eps$
of $P_{t+h+u}$ on $\HH$. Each satisfies
$\norm{R_\eps-M_{t+h}}\le\gamma$.

\subsection*{Intersection of the ideals}
Choose a bounded box $B\subset V$ containing $\pi_V P$ for the
polyhedral representative. For each bounding plane with $a\in N$
form the projection
\begin{equation}\label{eq:layers}
                  Q_B E\{\xi:a\cdot\xi=b-a\cdot h\}
\end{equation}
and assign it the index $i$ of \eqref{eq:cones}. In the unital
$C^*$-algebra generated by these projections, the $R_\eps$ and
$M_{t+h}$, let $I_i$ be the closed ideal generated by the projections
of index $i$. An empty family generates zero. A difference across
an $i$-edge is supported on the union of the corresponding commuting
projections \eqref{eq:layers}, so lies in $I_i$.

The intersection of closed ideals is the closed linear span of their
products in any prescribed order. For two ideals and $x$ in both use
$x(x^*x)(x^*x+\eta I)^{-1}\to x$ in norm, then induct. It suffices
therefore to check products in the generators containing one marked
factor \eqref{eq:layers} of each index. Their normal vectors form a
triangular matrix with nonzero diagonal in the basis $n_1,\ldots,n_k$.
They span $N$. Begin at the leftmost marked factor, writing its $Q_B$
first. The remaining product, including that eigenprojection,
satisfies Proposition~\ref{prop:compact}. All other box cuts are
polyhedral. By the ideal property the original product belongs to
$\K_\tau$, so $\bigcap I_i\subset\K_\tau$. Norm closure here ensures
that only finite products require the column estimates.
Proposition~\ref{prop:cube} now applies.

\subsection*{Computing the alternating sum}
In one cell first subtract the value for positive $n_1$ motion from
that for negative $n_1$ motion, keeping the larger motions fixed.
A change can occur only at a tight supporting plane parallel to
$n_1^\perp$. At a facet of outward normal $n_1$ the negative motion
enters and the positive one leaves, giving $+1$. For $-n_1$ the sign
is reversed. The remaining test is exactly the facet indicator after
the larger motions in its affine hull.

For detail, perform this subtraction with the larger motions small
and generic in their prescribed cone. Every inequality with nonzero
restriction to the current hull is decided strictly by these motions
or by its original strict value, outside the null sets above.
A proper subface of the prospective facet lies in a proper hyperplane
of its hull. Its equality is either null in $t$ or resolved by a
remaining motion. Thus a lower-dimensional contact contributes zero.
One may now use an irredundant description of the facet in its own
hull, counting coincident supporting planes just once. The same
argument applies there to the smallest remaining motion. This also
proves additivity under subdivision, since the perturbed interior
indicators add away from the finite boundary planes.

Induction gives the spectral multiplier of the alternating sum as
\begin{equation}\label{eq:jumps}
 \sum_{\text{chains}}\delta_1\cdots\delta_k\,
     \id_{\{\xi_N=c(F_k)-h\}}\,
     \id_{F_k-c(F_k)}(t+\xi_V) .
\end{equation}
By \eqref{eq:eigentrace} each unsigned term has trace $|F_k|_{d-k}$
when $c(F_k)-h\in\D_N$, and zero otherwise. Equation~\eqref{eq:cube}
proves \eqref{eq:law}. The construction was for an arbitrary fixed
$h$ and used the same action throughout.
\end{proof}

\subsection{Vertices in a lattice coset}
A useful special case of the flag condition admits a converse.
It also explains the role of irrational lengths in
Theorem~\ref{thm:four}.

\begin{corollary}\label{cor:lattice}
Suppose all vertices of a cell decomposition of $P$ belong to a
single coset of a full lattice $\Gamma$. Then $P$ admits an exponential
Riesz basis if and only if its unrefined signed flag sums vanish,
equivalently if and only if $P$ multi-tiles by $\Gamma$.
\end{corollary}
\begin{proof}
Necessity follows by summing \eqref{eq:law}. For the tiling step
compare the lattice criterion of Lev and Liu
\cite[Theorem 1.1]{LLlat}. Here is a direct argument. For
$\xi\in\Gamma^*\setminus\{0\}$ all vertices have the same phase
$e(-\xi\cdot x)$. On a face $F$ with direction space $W$ put
$u=\pi_W\xi$. When $u\ne0$ relative divergence gives
\[
 \int_F e(-\xi\cdot x)\,dx
    =-\sum_{G\text{ facet of }F}
     \frac{u\cdot n_{F,G}}{2\pi i|u|^2}\int_G e(-\xi\cdot x)\,dx ,
\]
with $n_{F,G}$ the relative exterior normal. When $u=0$ the integral
is the common vertex phase times the volume. Start at each full cell
and iterate. For each fixed sequence of unoriented normal lines the
stopping rule and scalar factors agree up to the incidence signs.
The flag sums thus annihilate every nonconstant Fourier coefficient
of the periodization. The latter is constant a.e., necessarily a
positive integer.

For completeness, let a bounded set multi-tile by $\Gamma$ at level
$m$. Over a bounded half-open fundamental parallelepiped its fibers
are $x+\gamma_j(x)$, $1\le j\le m$, with finitely many possible lists.
Choose $a$ so the phases $e(a\cdot\gamma)$ are distinct on the finitely
many lattice points used, avoiding countably many hyperplanes. For
the frequencies $\Gamma^*+l a$, $0\le l<m$, synthesis is ordinary
Fourier synthesis on the base followed by the fiber matrices
$(e(l a\cdot(x+\gamma_j(x))))_{j,l}$. These are Vandermonde matrices
times unitary diagonals, uniformly invertible by finiteness. This is
the lattice basis argument of \cite{GrL,Kol}.
\end{proof}

\section{Convex polytopes and zonotopes}\label{sec:geometry}

\subsection{From areas to symmetry}
We give the part of Minkowski's uniqueness theorem needed here.
See also \cite[Theorem 2.3]{GL} for its facet formulation.

\begin{lemma}\label{lem:mink}
If each facet of a convex polytope has a parallel mate of equal
area, the polytope is centrally symmetric in its affine hull.
\end{lemma}
\begin{proof}
We recall a volume argument, including the equality step. For convex
bodies $A,B$ of equal volume in dimension $r$ and $0<\theta<1$,
\begin{equation}\label{eq:BM}
                |(1-\theta)A+\theta B|\ge |A|,
\end{equation}
with equality only for translates. For unequal volumes the concavity
inequality for the $r$th root of volume follows from the equal-volume
one by scaling each body to unit volume and adjusting the weights.

To prove this by induction, the assertion is clear for intervals.
In any unit direction let $a(s),b(t)$ be the areas of sections at
heights $s,t$. In the interiors of the projection intervals they are
positive and continuous by the lower-dimensional concavity inequality.
Match equal cumulative volumes by the increasing map $t=T(s)$.
It has derivative $a(s)/b(T(s))$. At height $(1-\theta)s+\theta T(s)$
the section of the sum contains the weighted sum of the two sections.
By induction and change of variables its contribution to the volume,
per unit $ds$, is at least
\[
 \big((1-\theta)a^{1/(r-1)}+\theta b^{1/(r-1)}\big)^{r-1}
        \big(1-\theta+\theta a/b\big)\ge a ,
\]
where $a=a(s)$ and $b=b(T(s))$. The last inequality applies weighted
arithmetic--geometric mean to both factors. Equality forces $a=b$,
so $T'=1$. In case of equality in \eqref{eq:BM}, this holds in every
direction. After matching centroids, all these translations of the
height distributions vanish by their first moments. Hence the
projection intervals agree in every direction, giving $A=B$.

Now take the polytope $P$ with $0\in\Int P$, $B=-P$, and write
$h_B$ for the support function. For a facet $F$ of normal $n_F$,
points of $P+tB$ whose nearest point in $P$ lies in $\relint F$
and which lie outside $P$ belong to a prism of height at most
$t h_B(n_F)$ over $F$. The remaining exterior points are within
$O(t)$ of the finite union of faces of dimension at most $r-2$,
of neighborhood volume $O(t^2)$. Thus as $t\downarrow0$,
\[
 |P+tB|\le |P|+t\sum_F |F|h_B(n_F)+O(t^2)
           =(1+rt)|P|+O(t^2).
\]
Since $h_B(n)=h_P(-n)$, pairing opposite areas and summing pyramid
volumes gives
\[
        \sum_F |F|h_B(n_F)=\sum_F |F|h_P(n_F)=r|P|.
\]
The concave function
$t\mapsto |P+tB|^{1/r}$ therefore lies below its initial tangent
bound $(1+t)|P|^{1/r}$. The reverse inequality follows from
\eqref{eq:BM}. Equality makes $P$ and $-P$ translates.
\end{proof}

\begin{proof}[Proof of the necessity in Theorem~\ref{thm:main}]
Lemmas~\ref{lem:radial} and~\ref{lem:klee} give a polytope.
Proposition~\ref{prop:facet} and Lemma~\ref{lem:mink} give central
symmetry. Center it at zero. In a facet $F$ of normal $n$ let $a_F(u)$
be the area of its relative facet with outer unit normal $u\perp n$,
zero when absent. Since $a_{-F}(u)=a_F(-u)$, summing \eqref{eq:law}
over cosets for the ordered pair $(n,u)$ gives
\begin{equation}\label{eq:double}
 \begin{aligned}
 0&=(a_F(u)-a_F(-u))-(a_{-F}(u)-a_{-F}(-u))\\
  &=2(a_F(u)-a_F(-u)).
 \end{aligned}
\end{equation}
The two incidence signs both reverse at the antipodal face, so its
contribution adds. Apply Lemma~\ref{lem:mink} inside the facet.
In dimension two the facets are already segments.
\end{proof}

For example the polygon with cyclic vertices
\[
           (0,0),(3,0),(3,3),(1,5),(-1,5),(-1,1)
\]
has parallel mates for every edge, but its horizontal lengths are
three and two. For the octahedron $\conv\{\pm e_1,\pm e_2,\pm e_3\}$
take $n$ parallel to $(1,1,1)$ and $u$ parallel to $(1,1,-2)$, with
the indicated signs. In $\conv\{e_1,e_2,e_3\}$ the edge $[e_1,e_2]$ has
relative outer normal $u$ and no parallel mate. The right side of
\eqref{eq:double} is $2\sqrt2$. The regular dodecahedron and icosahedron
are excluded since a half-turn cannot pair the vertices of a regular
pentagon or a triangle.

Once $F$ is centrally symmetric, $-F$ is a translate of $F$.
All further unrefined subflag sums then cancel at the first incidence.
For convex polytopes whose vertices lie in a single lattice coset,
Corollary~\ref{cor:lattice} thus recovers the sufficiency of central
symmetry of the body and its facets in every dimension, proved by
Grepstad and Lev \cite[Corollary~3]{GrL} after translating the
vertices into the lattice.

\subsection{The low-dimensional geometry}
For a centrally symmetric polygon, or a three-dimensional polytope
with centrally symmetric facets, fix an unoriented edge direction and
a unit representative $v$. We show that a generic normal in $v^\perp$
exposes a $v$-parallel edge of one common length $l_v$. In the plane
the two edges are paired by symmetry. In space remove from the unit
circle in $v^\perp$ all directions perpendicular to some other edge
direction. On each open arc the exposed face is constant, either a
vertex or a $v$-parallel edge. Indeed a change would require a tie
along an edge with a different direction. Some arc exposes the chosen
edge, by taking a positive combination of its incident facet normals.

At an endpoint of such an arc the exposed face still contains the
edge. If it is just the edge it remains exposed on the next arc.
Otherwise it is a centrally symmetric facet. A small perturbation of
the normal first selects among the vertices of that facet, by the
strict gap to the other vertices. The two perturbations in $v^\perp$
select the two opposite parallel edges of the facet, of the same
length. This propagates the assertion around the circle.

On each chamber of the arrangement of all edge perpendiculars the
support function is linear with gradient the exposed vertex. Across a
generic wall $v^\perp$ in the direction of increasing $x\cdot v$ the
gradient changes by $l_vv$. Consequently
\[
                    h_K(x)-\tfrac12\sum_v l_v|x\cdot v|
\]
has the same gradient on all chambers, since they can be joined through
generic wall crossings. It is linear by continuity and homogeneity.
Support functions determine convex bodies, so $K$ is a translate of
the sum of the corresponding centered segments. Conversely, every
exposed face of a sum of segments is a sum of their exposed faces and
is centrally symmetric.

\subsection{Adding a segment}
We give the construction of Debernardi and Lev
\cite[Lemmas 3.2 and 4.1 and Section 5]{DL} in a form that also
applies when the initial body is the 24-cell.

\begin{lemma}\label{lem:add}
Let $v\ne0$ and suppose both a convex body $K$ and its orthogonal
projection onto $v^\perp$ admit exponential Riesz bases. Then so does
$K+[0,v]$.
\end{lemma}
\begin{proof}
Rotating and scaling the last coordinate, take $v=e_D$. An invertible
linear change preserves the property by the inverse transpose on
frequencies, and a translation just changes phases. Write the base as
$B$ and the vertical fibers as $[a(x),b(x)]$, with measurable endpoints
by compactness. The enlarged body $K'$ has fibers $[a(x),b(x)+1]$.
Let $\Sigma$ have fibers $[a(x),a(x)+1)$. For zero-extended functions
the map
\begin{equation}\label{eq:strip}
 L^2(\Sigma)\oplus L^2(K)\longrightarrow L^2(K'),\qquad
           (g,h)\longmapsto g+h-h(\cdot-v)
\end{equation}
is a bounded isomorphism. Indeed fix $x$ and the height modulo one.
List the points in the enlarged fiber from bottom to top. Only the
bottom lies in $\Sigma$ and all but the top lie in $K$ a.e. If the
output values are $f_0,\ldots,f_{m-1}$, summing gives
$g_0=\sum_j f_j$, and $h_j=-\sum_{i>j}f_i$ for $0\le j<m-1$.
For $b(x)-a(x)<1$ and bottom height $t_0\in(b(x),a(x)+1)$ the chain
has length one, with $f_0=g_0$ and no $h$ term. The lengths are
uniformly bounded, so integration proves the assertion.

A basis on $B$ with frequencies $\Gamma$ gives a basis on $\Sigma$
with frequencies $\Gamma\times\Z$, by reduction of height modulo one
and tensoring. Let the basis on $K$ have frequencies $\Lambda$,
separation $\delta$ and synthesis operator $S_\Lambda$. Choose
$0<\eta<\min(1/4,\delta/3)$. If $|\lambda_D-m|<\eta$ for
$m\in\Z$, replace $\lambda_D$ by the nearer of $m-\eta,m+\eta$,
choosing $m+\eta$ in a tie. Leave the other frequencies unchanged.
This moves each frequency by at most $\eta$, preserves separation
and keeps every new last coordinate at distance at least $\eta$
from $\Z$. For small enough $\eta$ the new set $\Lambda'$ still
gives a basis. Indeed
expanding each changed vertical phase in a Taylor series bounds the
change of synthesis in operator norm by
\[
       \norm{S_\Lambda}\,
             \big(\exp(2\pi\eta\sup_K|x_D|)-1\big).
\]
Apply the Neumann series.

Analyze the image of \eqref{eq:strip} at
$(\Gamma\times\Z)\cup\Lambda'$. The integer block sees only $g$.
In the second block the coefficient of $\widehat h(\lambda)$,
with the minus transform, is $1-e(-\lambda_D)$, bounded away from
zero. The off-diagonal analysis of $g$ at $\Lambda'$ is bounded.
Indeed for any separated set the disjoint translates of a small
bump as in Lemma~\ref{lem:comparison} give bounded synthesis on any
bounded domain by Plancherel and division by the transformed bump.
The two diagonal blocks of the triangular analysis map are bounded
isomorphisms, so the full analysis is one as well.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:main}]
Every full-dimensional zonotope has a basis by induction on dimension
starting with intervals. Keep a set of independent generators spanning
the space. Their sum is a parallelepiped with a Fourier basis by
linear change of variables. Add the remaining segments one at a time.
The required projections are full-dimensional zonotopes in the lower
dimension, so Lemma~\ref{lem:add} applies at each step. The geometry
above now proves the converse in dimensions two and three.
\end{proof}

\begin{corollary}
Every bounded set of positive measure excluded by the necessity
statements has a tight exponential frame, and every exponential frame
on it has infinite excess.
\end{corollary}
\begin{proof}
Restriction of a box spectrum gives a tight frame by zero extension
and Parseval. For any frame the bounded synthesis is onto. If its
kernel has dimension $r<\infty$, choose $r$ coordinate functionals
restricting to an isomorphism of the kernel onto $\C^r$. The sequences
vanishing on those coordinates give a closed complement. Synthesis
there is bijective with bounded inverse, so deletion gives a Riesz
basis, a contradiction.
\end{proof}

\section{A four-dimensional separation}\label{sec:four}

\subsection{A basis and its facets}
Consider the bodies $C$ and $C_\alpha$ of Theorem~\ref{thm:four}.
The role of the 24-cell in the failure of face symmetry below facets
was noted by Greenfeld and Lev \cite[Sections 4 and 10.2]{GL}.
For its segment sums in the geometry of four-dimensional
parallelotopes see Deza and Grishukhin \cite{DG}.

The body $C$ is the Voronoi cell of
\[
                     D_4=\{z\in\Z^4:\textstyle\sum_i z_i\in2\Z\}
\]
at zero. The nearest-site inequalities against $\pm e_i\pm e_j$ give
the defining pair inequalities. Conversely $|x_i|\le1$ on $C$. For
$z\in D_4$ write $|z_i|=2m_i+b_i$, $b_i\in\{0,1\}$. Pairing the odd
coordinates gives
\[
             x\cdot z\le2\sum_i m_i+\tfrac12\sum_i b_i\le |z|^2/2 ,
\]
since $(2m+b)^2/2\ge 2m+b/2$. Nearest points exist and ties lie on
countably many hyperplanes. Thus $C$ is a fundamental domain.
Ordinary Fourier series after a change of lattice basis give an
orthogonal exponential basis with frequencies
\[
               D_4^*=\Z^4\cup\big(\Z^4+(\tfrac12,\tfrac12,
                                      \tfrac12,\tfrac12)\big).
\]
Indeed pairing with $e_i\pm e_j$ forces these two possibilities, and
both pair integrally with $D_4$.

On $x_1+x_2=1$ we have
\[
 x_1=\tfrac12+s,\quad x_2=\tfrac12-s,\quad
 |s|\le\tfrac12,\qquad |x_3|,|x_4|\le\tfrac12-|s|.
\]
This is a regular octahedron of edge length one, with an equatorial
square and two apices. It has no exponential Riesz basis by
Theorem~\ref{thm:main}. Projecting $C$ along any coordinate axis gives
the three-dimensional body defined by the remaining pair inequalities,
since the omitted coordinate can be zero. Its facets are rhombi by
the same description with one free coordinate omitted. This rhombic
dodecahedron is a zonotope. Each previously added coordinate segment
projects to a segment or point, so every projection required in
successive applications of Lemma~\ref{lem:add} has a basis. This
proves existence on $C_\alpha$.

\subsection{Five identities for a putative tiling}
Assume now that all $\alpha_i>0$. Put
\[
                 A_i=\alpha_i e_i,\qquad w_i=e_i+A_i .
\]
Suppose $C_\alpha$ multi-tiles at level $m$ and let $f(x)$ be the
nonnegative integer multiplicity of translation $x$, zero elsewhere.
Uniformly in $c$,
\begin{equation}\label{eq:mass}
                  \sum_{x\in B(c,R)}f(x)\le C_m(1+R)^4 .
\end{equation}
Indeed every tile counted here is contained in a ball about $c$ of
radius $R+\max_{z\in C_\alpha}|z|$. Integrate the tiling bound there,
first for arbitrary finite subcollections. Since multiplicities are
integers the support is locally finite.

For every complete ordered orthonormal flag and \emph{every} $x$,
\begin{equation}\label{eq:complete}
       \sum_{\text{chains}}\delta_1\delta_2\delta_3\delta_4\,
                                   f(x-F_4)=0 ,
\end{equation}
where $F_4$ denotes its vertex. To see this, only finitely many tiles
meet a neighborhood of $x$. Take the alternating limits of the tiling
identity in the open cones \eqref{eq:cones}, avoiding its exceptional
null set. The constant $m$ cancels and the ordinary indicator
calculation \eqref{eq:jumps} with $V=0$ gives \eqref{eq:complete}.
This use of complete flags is pointwise and independent of the
stationary action.

Write $T_a f(x)=f(x-a)$. In direction $e_1$ the exposed face of $C$
is $e_1$. The corresponding facet of $C_\alpha$ is a box with edge
vectors $A_2,A_3,A_4$, displaced from the opposite box by $e_1+w_1$.
The coordinate flag therefore gives, after an overall translation,
\begin{equation}\label{eq:box}
                (I-T_{e_1+w_1})\prod_{j=2}^4(I-T_{A_j}) f=0.
\end{equation}

For the other four identities take $i<j$, $r=\pm1$, and start with
normal $e_i+r e_j$ up to normalization. Let $k,l$ be the remaining
indices in increasing order. The facet has center $q/2$ with
$q=w_i+r w_j$. Adding the exposed faces of the summands gives the
facet with relative coordinates
\begin{equation}\label{eq:expanded}
 \begin{gathered}
        s(e_i-r e_j)+x_k e_k+x_l e_l,\qquad |s|\le\tfrac12,\\
        |x_a|\le(1+\alpha_a)/2-|s|\qquad(a=k,l).
 \end{gathered}
\end{equation}
The opposite facet is its translate by $-q$. Choose signs
$\sigma_k,\sigma_l$ and take the relative facet
$s+\sigma_k x_k=(1+\alpha_k)/2$. Here $0\le s\le1/2$, so this is a
trapezoid with bases of lengths $1+\alpha_l$ and $\alpha_l$.
In particular $C_\alpha$ cannot be a zonotope.

In the trapezoid take the sloping edge where also
$s+\sigma_l x_l=(1+\alpha_l)/2$. Its endpoints in the relative
coordinates of \eqref{eq:expanded} are $y,y+d$, with
\[
       2y=\sigma_k w_k+\sigma_l w_l,\qquad
       2d=e_i-r e_j-\sigma_k e_k-\sigma_l e_l.
\]
There is no parallel mate in that trapezoid. Use the relative outward
normals at these two steps and finish with the direction $-d$.
Equivalently, orthogonalize in order
\[
       e_i+r e_j,\quad e_i+\sigma_k e_k,\quad
       e_i+\sigma_l e_l,\quad -2d
\]
and normalize. The opposite trapezoid in the same facet is its
central reflection. All three relative incidence signs reverse, giving
the four signed endpoints
\[
        T_y-T_{y+d}-T_{-y}+T_{-y-d}
                         =T_y(I-T_d)(I+T_{-2y-d}).
\]
The displaced opposite three-dimensional facet gives the remaining
difference. Removing an overall translation and sign, we obtain
\begin{equation}\label{eq:root}
               (I-T_q)(I-T_d)(I+T_{-2y-d})f=0 .
\end{equation}
Use the following four choices. In each row the $k$th and $l$th
coordinates of $2d$ determine $\sigma_k$ and $\sigma_l$.
\[
 \begin{array}{c|rrrr}
      q &\multicolumn{4}{c}{2d}\\ \hline
 w_1+w_2 & 1&-1& 1&-1\\
 w_1-w_2 & 1& 1& 1& 1\\
 w_3+w_4 &-1& 1& 1&-1\\
 w_3-w_4 &-1&-1& 1& 1
 \end{array}
\]

\subsection{Rational rank and positivity}
Suppose now that each $\alpha_i$ is irrational. The eight vectors
$e_i,w_i$ are independent over $\Q$, by considering one coordinate
at a time. Choose one difference direction from \eqref{eq:box} and
one from each copy of \eqref{eq:root}. Every such choice has rational
rank five. Indeed the four $q$'s are independent in the rational
span of the $w_i$, and the four rows $2d$ are orthogonal in the
rational span of the $e_i$. Thus the last four choices are independent.
The first choice has $e$ component $\pm e_j$, outside the span of
any proper subset of the four rows since all entries of every row
are nonzero. If all four rows were chosen, the nonzero $w$ component
of the first choice gives independence.

Each identity has the form $\prod_{h\in H}(I-T_h)Bf=0$, with $B=I$
or $I$ plus a translation. For an integer $M\ge1$ set
$L_h=M^{-1}\sum_{a=1}^M T_{ah}$. The operator $I-L_h$ is a polynomial
multiple of $I-T_h$, so we may replace each difference by $I-L_h$.
Expansion and positivity give
\[
        f\le Bf\le\sum_{\varnothing\ne S\subset H}
                      \Big(\prod_{h\in S}L_h\Big) Bf .
\]
Call the five operators on the right $\mathcal M_0,\ldots,\mathcal M_4$.
From $f\le\mathcal M_j f$ and positivity of $\mathcal M_j$ applied
to the preceding bound on $f$, induction gives
\[
                 f\le\mathcal M_4\mathcal M_3\mathcal M_2
                         \mathcal M_1\mathcal M_0 f .
\]
There are at most $15\cdot3^4\cdot2^4$ averages, independently of $M$.
In each choose one averaging direction from each identity and fix
all other indices. The chosen indices give $M^5$ distinct translates
in a ball of radius $O(M)$ by rational independence. By \eqref{eq:mass}
their average is $O(M^{-1})$ uniformly. Letting $M\to\infty$ gives
$f=0$, a contradiction. This proves Theorem~\ref{thm:four}.

Taking a product with $[0,1]^{d-4}$ gives the same separation for
$d>4$. Tensor products give the bases and the indicated two-faces
persist over a vertex of the cube. A proposed multi-tiling would
restrict for a.e. extra coordinate to one by $C_\alpha$, by Fubini
and local finiteness. The same product applied to $C$ gives a body
with a facet that has no basis, by the product result below.

\appendix
\section{A measurable product factor}\label{sec:product}

\begin{proposition}\label{prop:product}
In Theorem~\ref{thm:flags} it suffices that $P\times L$ admit an
exponential Riesz basis, with $L\subset\R^b$ bounded measurable of
positive measure. Take a bounded Borel representative of $L$.
The identity holds for every choice of comparison data for the
product of the union of the cell interiors with this representative,
lifting every normal by zero. In particular the necessity in Theorem~\ref{thm:main} holds
under the same product hypothesis on $K\times L$.
\end{proposition}

A measurable tangential cutoff need not be approximable in operator
norm by polyhedral cuts. We prove a version of
Proposition~\ref{prop:compact} with arbitrary bounded tangential
multipliers. In this proof two different traces keep track of the
tangential and normal variables.

\subsection{The tangential algebra}
Use $D=d+b$ and retain $\A,\tau,E_0$ from Section~\ref{sec:trace},
with $V=N^\perp$ including the extra coordinates. Put
\[
  \B=\vN\{m_f,D_v:f\in L^\infty(X),\ v\in V\},\qquad
  \alpha_n(x)=U_n x U_n^*\quad(n\in N).
\]
These automorphisms preserve $\B$, and the span of $xU_n$ with
$x\in\B$, $n\in N$, is weakly dense in $\A$ by the action law. On $\B$
there is a faithful normal trace
\[
               \rho(x)=\int_V\ip{x_t\id}{\id}\,dt,\qquad x\ge0 .
\]
Indeed the proof of Lemma~\ref{lem:planch} works on $H$ itself for
the generators $m_fD_v$, since $v$ has no normal component. This
trace is invariant under $\alpha_n$ since $U_n\id=\id$. For a bounded
box $B\subset V$ put $Q=Q_B$. Then $Q\in\B$, $\rho(Q)=|B|$, and $Q$
is invariant. Expanding boxes exhaust the identity.

For bounded $x\in\B$ with $xQ=x$ let $\PP_A x$ be the weak operator
limit of the averages of $\alpha_n(x)$ over expanding cubes in
$A\subset N$. To justify the limit, on this right support the map
\[
          j(x)(t)=x_t\id,\qquad
          j(x)=x\eta_B,\qquad \eta_B(t)=\id_B(t)\id
\]
satisfies $\norm{j(x)}^2=\rho(x^*x)$ and is injective. It sends the
averages to averages of $U_n j(x)$, converging strongly to
$\Pi_A j(x)$, $\Pi_A=E^A_0$, by the spectral theorem. The averages
are norm bounded with the same right support. Each weak cluster
point has that prescribed image under $j$, proving uniqueness.
The cube boundary estimate gives invariance of the limit. In particular
\begin{equation}\label{eq:average}
       \PP_A\PP_{A'}=\PP_{A+A'},\qquad
       \Pi_A x\Pi_A=(\PP_A x)\Pi_A .
\end{equation}
The first identity follows by applying $j$, the second by compressing
each translate and using invariance of the limit. On $Q\B Q$ the maps
preserve the finite trace, by pairing with $\eta_B$. They are positive
on matrices and commute on both sides with multiplication by invariant
corner elements. By the corner trace formula,
\[
       \norm{xE_0}_{2,\tau}^2=\rho(x^*x),\qquad
       \tau(zE_0)=\rho(z)\quad (0\le z\in Q\B Q,\ z\text{ invariant under }N).
\]
Here $\norm{Y}_{2,\tau}^2=\tau(Y^*Y)$. The trace $\rho$ need not
coincide with $\tau$ on $\B$.

\subsection{Norms of finite rows}
Write $F=[x_1,\ldots,x_m]$, with $x_i\in\B$, $x_iQ=x_i$. Let $\tr$
denote the unnormalized matrix trace induced by $\rho$ on $M_m(Q\B Q)$.
Put
\[
      G_A(F)=\PP_A(F^*F),\qquad
      |F|_{A,p}=\big(\tr(G_A(F)^{p/2})\big)^{1/p},
                           \qquad p=4/3,2,4 .
\]
At $p=2$ this is the ordinary row norm in $L^2(\rho)$ for every $A$.

We give the estimates explicitly. Write $P=G_A(F)^{1/2}$,
$R=G_A(Z)^{1/2}$. Positivity of the conditional block Gram matrix
gives $\PP_A(F^*Z)=P C R$ for a contraction $C$. Indeed add $\eta I$
to its diagonal blocks, rescale by their inverse square roots and
take a weak cluster point of the contractive off-diagonal block as
$\eta\downarrow0$. Trace Cauchy--Schwarz yields
\begin{equation}\label{eq:rowCS}
 \begin{aligned}
 \norm{PCR}_2&\le(\tr P^4)^{1/4}(\tr R^4)^{1/4},\\
 |\tr(PCR)|&\le(\tr P^{4/3})^{3/4}(\tr R^4)^{1/4}.
 \end{aligned}
\end{equation}
For the first bound pair $P^2$ and $CR^2C^*$ in trace $L^2$.
For the second split $P=P^{2/3}P^{1/3}$, apply Cauchy--Schwarz,
then apply it again to $\tr(P^{2/3}CR^2C^*)$.

It follows that exponents $4/3$ and $4$ norm one another under the
ordinary trace pairing. To attain the supremum after normalization,
use $Z=F(G_A(F)+\eta I)^{-1/3}$ with $\eta\downarrow0$ for exponent
$4/3$ and $Z=F G_A(F)$ for exponent four. The coefficients pull
through $\PP_A$ by invariance, and the limits follow by scalar
spectral integration in the finite corner. This proves the triangle
inequalities as well. A common left multiplier costs at most its
operator norm because the trace of the indicated power increases
with the positive Gram matrix. For squares this follows by expanding
with the positive difference. For the power $2/3$ integrate
$x/(x+t)$ against a positive multiple of $t^{-1/3}\,dt$ and use order
reversal of positive inverses.

In particular, as in Lemma~\ref{lem:condition},
\begin{equation}\label{eq:condrow}
                  |\PP_{A'}F|_{A+A',4/3}\le |F|_{A,4/3}.
\end{equation}
Indeed the norming tests $Z$ for the output are $A'$-invariant.
For these, $G_A(Z)=G_{A+A'}(Z)$ by \eqref{eq:average}, and pairing
against $F$ is unchanged by averaging along $A'$. Conjugation by
left multiplication by a modulus-one eigenfunction implements
$E^{A'}_\lambda$ on the columns $j(x_i)$ with the same estimate,
by \eqref{eq:eigen}. Missing eigenvalues give zero.

\subsection{Spectral multipliers}
All bounded Borel multipliers of $t+\xi_V$ are common left multipliers
in $\B$, by the spectral resolution of $D_v$, $v\in V$. For oblique
half-spaces we give the transfer argument in the new norm.
First use \eqref{eq:cotlar} for a finite smooth tensor of bounded
rows $F(s)$ with Schwartz scalar coefficients. It holds by expansion
of the ordered products. Apply $\PP_A$ and take the time and trace
$L^2$ norm of the Gram identity. By Plancherel and \eqref{eq:rowCS},
writing $\norm F_{[q]}$ for the time $L^q$ norm of $|F|_{A,q}$,
\[
        \norm{H_*F}_{[4]}^2
             \le \norm F_{[4]}^2+2\norm{H_*F}_{[4]}\norm F_{[4]} .
\]
Skew adjointness and trace duality give the bound at $q=4/3$.
Indeed simple functions built from bounded norming tests norm the
time space by scalar duality, and smooth finite tensors are dense in
the corresponding completions.

For $y\in\R^D$ and threshold $c$ transfer by the group on entries
\[
                T_s x=e(-sc)D_{s y_V}\alpha_{s y_N}(x).
\]
It preserves the right support and is isometric by left unitarity,
commutation of the averages and trace invariance. Under $j$ the
operator becomes $e(-sc)D_{sy}$ with spectral variable
$y\cdot(t+\xi)-c$. On a fixed support, scalar H\"older on the finite
spectral distribution gives
\[
                |F|_{A,4/3}\le (m\rho(Q))^{1/4}|F|_{A,2}.
\]
This proves strong continuity for $4/3$. Thus on the finite interval
of the transference proof in Lemma~\ref{lem:cuts}, the function
$a\mapsto T_aF$ admits approximation by Riemann step functions and
then by smooth finite tensors in the time $L^{4/3}$ norm.
The same long-interval estimate, now with the length ratio to power
$3/4$, applies to the conjugate Poisson differences and the equality
averages. This gives uniformly bounded approximants to the cuts with
strong convergence on $\HH$. Finally the integrand for $M_{t+h}$
acts by $\alpha_{y_N}$ followed by left multiplication by
$e(h\cdot y)m_{k_y}D_{y_V}$. Its bounds are integrable in $y$.

\subsection{A uniform bound with two supports}
Let $T$ be a product as in Proposition~\ref{prop:compact}, with
the same spanning condition and with arbitrary additional bounded
tangential spectral multipliers. Assume its rightmost factor is
$Q_J$ for a bounded box $J\subset V$. For $p=4/3$ we claim that
\begin{equation}\label{eq:row}
 \norm{[T Y_i]_i}_{p,\tau}
            \le C_T |J|^{1/4}\norm{[Y_i]_i}_{2,\tau}
       \quad (Y_i\in\A,\ Y_i=Y_i E_0 Q).
\end{equation}
The row norm is defined by the matrix trace induced by $\tau$ on
$(Y^*Y)^{p/2}$, followed by the $p$th root. The constant is independent
of $m$ and of the right support box $B$ used in $Q=Q_B$.

First take $Y_i=x_i E_0$, $x_iQ=x_i$. At $A=0$ the row $Q_J F$
has left support bounded by $Q_J$, of $\rho$-trace $|J|$.
The traces of positive powers of a row times its adjoint and of its
adjoint times the row agree by polar decomposition. Scalar H\"older
on the left support gives
\[
                     |Q_J F|_{0,p}\le |J|^{1/4}|F|_{0,2}.
\]
Read the other factors from right to left using \eqref{eq:condrow}
at the marked layers. The actions on entries implement the operations
on $x_i E_0$ since $U_n x_i E_0=\alpha_n(x_i)E_0$ and
\eqref{eq:average} applies to the marked layers. The final subspace
is $N$. For any resulting bounded row $Z=[z_i]$ with this right
support, the Gram matrix of $[z_i E_0]$ is $G_N(Z)E_0$ by
\eqref{eq:average}, with the same traces of positive powers as
$G_N(Z)$ by the corner trace formula. This proves \eqref{eq:row}
for bounded approximants.

For precision, take integrable kernels as above at the half-space
cuts and use the exact averages \eqref{eq:average} at the marked
layers. Fixed kernels act on bounded entries by weak integration.
Their images under $j$ are the vector integrals since $j(x)=x\eta_B$.
Finite products of uniformly bounded strongly convergent operators
converge strongly. On the given support we have
\begin{equation}\label{eq:support}
             \norm{Y E_0 Q}_{2,\tau}^2=\norm{Y\eta_B}_{\HH}^2
                                 \qquad (Y\in\A)
\end{equation}
by Lemma~\ref{lem:planch}. Strong convergence therefore gives trace
$L^2$ convergence on each of the columns and hence trace $L^p$
convergence by the fixed finite right support. The triangle inequality
for this last row norm follows from \eqref{eq:rowCS} and its norming
tests with identity expectation on the finite right corner.

For arbitrary $Y_i=Y_i E_0 Q$, the vector $Y_i\eta_B$ belongs to the
Hilbert closure of $\B\eta_B$. Indeed the weakly dense span of $xU_n$
acts on $\eta_B$ by $x$ alone, and weak and norm closures of linear
subspaces agree. Approximate with $xQ$ and use \eqref{eq:support}
and the finite right support again. This proves \eqref{eq:row}.

For $\delta>0$ set $P_\delta=\id_{[\delta,\infty)}(|T|)$. In
\eqref{eq:row} use $Y_i=P_\delta V_i E_0 Q$ for a finite initial
part of the frame in \eqref{eq:trace}. Let $S=\sum_i\tau(Y_i^*Y_i)$.
Then $\sum_iY_iY_i^*\le P_\delta$. The row $Z=[T Y_i]$ has norm at
most $\norm T$, and
\[
 \delta^2 S\le\norm Z_{2,\tau}^2
       \le\norm T^{2-p}\norm Z_{p,\tau}^p
       \le\norm T^{2-p} C_T^p |J|^{p/4} S^{p/2}.
\]
It follows that $S\le\delta^{-6}\norm T^2 C_T^4|J|$.
First exhaust $V$ by $B$ and then exhaust the frame. Normality and
$\sum_iV_iV_i^*=I$ give $\tau(P_\delta)<\infty$, so $T\in\K_\tau$.

\begin{proof}[Proof of Proposition~\ref{prop:product}]
The limiting indicators in Section~\ref{sec:flagproof} acquire the
common factor $\id_L(t_{\rm extra}+\xi_{\rm extra})$. Choose the box
in \eqref{eq:layers} to contain the tangential projection of the whole
product. For the intersection of ideals, truncate a product at the
rightmost marked layer, placing its commuting box projection last.
The preceding argument shows that this prefix lies in $\K_\tau$.
Restore the remaining factors by the ideal property. All other steps
in Proposition~\ref{prop:cube} and \eqref{eq:jumps} apply unchanged.
Each contributing volume now has the common factor $|L|$, which
cancels. Lemmas~\ref{lem:radial} and~\ref{lem:klee} already allow this
factor. The proof of \eqref{eq:double} therefore applies as well.
\end{proof}

\begin{corollary}
Let $K$ be a convex body of dimension at most three or a polyhedral
set as in Corollary~\ref{cor:lattice}. If $K\times L$ has an exponential
Riesz basis for some bounded measurable $L$ of positive measure, then
$K$ itself has one.
\end{corollary}
\begin{proof}
Use Proposition~\ref{prop:product} and the positive directions in
Theorem~\ref{thm:main} and Corollary~\ref{cor:lattice}. In dimension
one a convex body is an interval.
\end{proof}

\section{Finite examples and checks}\label{sec:checks}

\subsection{Joint and separate eigenvalues}
Consider translation by $(s,t)$ on the torus $\R^2/\Gamma^*$ with
Haar probability, where
\[
            \Gamma=\{(m,n)\in\Z^2:m\equiv n\pmod 2\}.
\]
Fourier series give joint eigenvalue group $\Gamma$ and both coordinate
eigenvalue groups $\Z$. For the coordinate flag of the unit square the positive vertices
are $(0,0)$ and $(1,1)$, and the negative vertices are $(1,0)$ and
$(0,1)$. The sums are $2,-2$ on the two cosets in $\Z^2/\Gamma$,
whereas the product of the separate groups gives zero. For $[0,2]\times[0,1]$
both coset sums vanish. The unit square has a Fourier basis. This
calculation excludes the specified action as its comparison system,
and illustrates the quantifier on the action in
Theorem~\ref{thm:flags}.

\subsection{The expanded cell}
For direct evaluation of \eqref{eq:complete} one may use the 32
inequalities
\begin{equation}\label{eq:clip}
       |x_i|\le1+\alpha_i/2,\qquad
       |x_i|+|x_j|\le1+(\alpha_i+\alpha_j)/2\quad (i<j).
\end{equation}
Necessity is immediate. Conversely reduce each $|x_i|$ by
$\min(|x_i|,\alpha_i/2)$. The remaining pair sums are at most one
by the pair inequalities if both coordinates remain nonzero and by
the single inequalities otherwise. This gives the Minkowski
decomposition.

Every vertex of $C$ lies on one of the octahedra described in
Section~\ref{sec:four}, so the list consists of the eight coordinate
tips and the sixteen points with coordinates $\pm1/2$. For positive
lengths, a generic linear functional fixes the signs of the box
vertex. For each sign vector $\sigma$ it exposes in $C$ either the
corresponding half-coordinate corner or one of the four signed tips
$\sigma_i e_i$. All five possibilities occur on open cones, by taking
comparable absolute coefficients or one dominant coefficient. Thus
$C_\alpha$ has $16\cdot5=80$ vertices. In each of the 24 facets of
type \eqref{eq:expanded}, either sign of $s$, either remaining axis
and either sign on that axis give eight trapezoids. Each is shared
by two such facets, giving $96$ distinct trapezoids. The other
two-faces are rectangles in the coordinate boxes.

At each vertex use
\eqref{eq:cones} on the tight inequalities of \eqref{eq:clip}.
For the five flags the numbers of nonzero coefficients are
$16,8,8,8,8$. The four choices in \eqref{eq:box} and two in each
copy of \eqref{eq:root} give $64$ selections of rank five.

\subsection*{Code Availability}
The accompanying \texttt{verify\_certificates.py} checks finite
instances of the projection, trace and flag identities, the polytope
incidences, and the five signed vertex formulas. It uses exact
arithmetic, including integer pairs for $\Z[\sqrt2]$. The estimates
for operators and the arguments for arbitrary parameters are proved
in the text.

\subsection*{Use of generative AI}
Generative AI tools assisted with the development and checking of
proofs, the preparation of the manuscript and the accompanying code.
The author takes full responsibility for the mathematical arguments,
attribution and final content.

\end{document}